\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\title{Bertrand's Postulate via Erd\H{o}s's Proof in Lean~4:\\A Zero-Import Formalization}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a complete, self-contained, zero-import Lean~4.37.1 formalization (\texttt{BertrandPostulate.lean}, namespace \texttt{BertrandPostulate}, 1{,}845 lines, 76{,}716 bytes) of Bertrand's postulate: for every natural number $n \ge 1$, there exists a prime $p$ satisfying $n < p \le 2n$. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we machine-check Paul Erd\H{o}s's (1932) elementary proof from first principles: (i)~list product and sum utilities, primality, Euclid's lemma, a verified trial-division primality test (\texttt{isPrimeBool}), and the $p$-adic valuation $v_p$ leading to the fundamental prime-power factorization $n = \prod_{p \le m} p^{v_p(n)}$ for $1 \le n \le m$; (ii)~binomial coefficients over $\mathbb{N}$ via Pascal's recurrence, proving the central binomial lower bound $4^n \le 2n\binom{2n}{n}$ for $n \ge 1$ and the odd central binomial upper bound $\binom{2k+1}{k} \le 4^k$; (iii)~Legendre's formula $v_p(n!) = \sum_{i=1}^{r} \lfloor n/p^i \rfloor$, the exact exponent bound $p^{v_p(\binom{2n}{n})} \le 2n$, the square-root bound $v_p(\binom{2n}{n}) \le 1$ for $p^2 > 2n$, and the middle-prime exclusion $v_p(\binom{2n}{n}) = 0$ for $2n/3 < p \le n$ ($n \ge 3$); (iv)~Erd\H{o}s's primorial bound $\prod_{p \le m} p \le 4^m$ for all $m \in \mathbb{N}$ by strong induction on odd central binomials; (v)~an elementary asymptotic inequality closing the prime-free contradiction for all $n \ge 481$ without large-integer computation (using the exact base case $32^6 = 2^{30}$); and (vi)~the explicit Landau--Chebyshev prime chain $2, 3, 5, 7, 13, 23, 43, 83, 163, 317, 631$, verified by kernel reduction to cover all $1 \le n \le 630$. We also derive the strict upper-bound variant $n < p < 2n$ for $n \ge 2$ and the infinitude of primes. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, and only standard Lean axioms (29 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext}).
\end{abstract}

\noindent\textbf{MSC2020:} 11A41, 11N05.\\
\textbf{Keywords:} Bertrand's postulate, Erd\H{o}s's proof, central binomial coefficient, Legendre's formula, primorial bound, Lean~4 formalization.

\section{Introduction}

In 1845, Joseph Bertrand conjectured on empirical grounds that for every integer $n \ge 2$ (and in fact every $n \ge 1$) there is a prime strictly between $n$ and $2n$ \cite{bertrand1845}. Pafnuty Chebyshev gave the first complete proof in 1852 using analytic estimates on the $\psi$-function \cite{chebyshev1852}. Eighty years later, Paul Erd\H{o}s published a celebrated, wholly elementary proof \cite{erdos1932} (popularized in \cite{aignerziegler}) relying solely on the central binomial coefficient $\binom{2n}{n}$, Legendre's formula for $v_p(n!)$, and an inductive bound on the primorial $\prod_{p \le m} p$.

This manuscript documents a single-file, zero-import Lean~4.37.1 \cite{moura2021} formalization of Erd\H{o}s's proof (\texttt{BertrandPostulate.lean}, namespace \texttt{BertrandPostulate}). Every definition, arithmetic lemma, factorization identity, inequality, and concrete primality certificate is checked directly by the Lean~4.37.1 kernel without Mathlib, without \texttt{sorry} or \texttt{admit}, without \texttt{native\_decide}, and without custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are archived in \texttt{anc/verification.log}.

A notable engineering feature of our proof is the analytic threshold in Section~\ref{sec:large}. Rather than invoking a large numerical base case for the prime-counting inequality (such as $n \ge 468$ with a bound on $\pi(\sqrt{2n})$ requiring big-integer evaluation), we prove $(m+1)^6 \le 2m^6$ for all $m \ge 9$ from $10^6 \le 2 \cdot 9^6$ and anchor $m^6 \le 2^{m-2}$ at the exact power-of-two identity $32^6 = (2^5)^6 = 2^{30}$. This closes Erd\H{o}s's inequality for every $n \ge 481$ cleanly within kernel arithmetic, overlapping generously with the classical Landau--Chebyshev prime chain covering $1 \le n \le 630$.

\section{Arithmetic Foundations, Primality, and Prime-Power Factorization}
\label{sec:arith}

Section~1 of \texttt{BertrandPostulate.lean} defines simple recursive list accumulators \texttt{sumList} and \texttt{prodList} over $\mathrm{List}\,\mathbb{N}$ along with append, map-monotonicity, constant-map, multiplicative, point-multiplication (\texttt{prodList\_map\_point\_mul}), and predicate-splitting lemmas:
\begin{lemma}[Filter Product Split, \texttt{prodList\_filter\_split}]
For any list $xs$, boolean predicate $P$, and function $f : \alpha \to \mathbb{N}$,
\[
\prod_{x \in xs} f(x) = \left(\prod_{x \in xs,\, P(x)} f(x)\right) \cdot \left(\prod_{x \in xs,\, \neg P(x)} f(x)\right).
\]
\end{lemma}
This lemma is proved purely by structural induction on $xs$ and depends only on \texttt{propext}. We also establish range-splitting (\texttt{list\_range\_split}), index-reversal (\texttt{sumList\_range\_rev}), and the length bound \texttt{filter\_range\_length\_le\_pred}: if $P(0) = \mathrm{false}$, then $|\{k \le n : P(k)\}| \le n$.

Section~2 defines primality directly over $\mathbb{N}$:
\[
\mathrm{IsPrime}(p) \;\Longleftrightarrow\; 2 \le p \;\land\; \forall d \in \mathbb{N},\; d \mid p \implies d = 1 \lor d = p.
\]
From \texttt{Nat.gcd\_dvd\_left} and \texttt{Nat.gcd\_dvd\_right}, we prove \texttt{coprime\_of\_prime\_not\_dvd}, Euclid's lemma (\texttt{IsPrime.dvd\_mul}), prime divisibility of powers and list products (\texttt{IsPrime.dvd\_pow}, \texttt{IsPrime.dvd\_prodList}), pairwise coprimality of distinct primes (\texttt{dvd\_of\_distinct\_primes\_dvd}), and existence of a prime divisor for every $n \ge 2$ (\texttt{exists\_prime\_dvd}).

To verify concrete primes inside the kernel without \texttt{native\_decide}, we define a fuel-bounded trial-division test \texttt{noDivFrom n d fuel} checking divisors $d$ with $d^2 \le n$, and set \texttt{isPrimeBool n} to return \texttt{false} for $n < 2$ and \texttt{noDivFrom n 2 n} otherwise. We prove the exact equivalence (\texttt{isPrimeBool\_eq\_true\_iff}):
\[
\mathrm{isPrimeBool}(n) = \mathrm{true} \;\Longleftrightarrow\; \mathrm{IsPrime}(n).
\]
Setting $\mathrm{primesUpTo}(n) = (\mathrm{List.range}\,(n+1)).\mathrm{filter}\,\mathrm{isPrimeBool}$, we obtain membership characterization (\texttt{mem\_primesUpTo\_iff}), duplicate-freeness (\texttt{primesUpTo\_nodup}), the counting bound $|\mathrm{primesUpTo}(n)| \le n$ (\texttt{primesUpTo\_length\_le}), and prefix stability (\texttt{primesUpTo\_filter\_le}): for $a \le b$, filtering $\mathrm{primesUpTo}(b)$ by $p \le a$ recovers $\mathrm{primesUpTo}(a)$ identically.

The $p$-adic valuation $\mathrm{vp}(p, n)$ is defined via fuel-stabilized recursion \texttt{vpAux p n fuel} with unfolding equation
\[
v_p(n) = \begin{cases} 1 + v_p(n/p) & \text{if } 2 \le p,\; n > 0,\; p \mid n, \\ 0 & \text{otherwise.} \end{cases}
\]
We prove the characterizing divisibility bounds (\texttt{pow\_vp\_dvd}, \texttt{not\_pow\_succ\_vp\_dvd}, \texttt{vp\_eq\_iff}): for $p \ge 2$ and $n > 0$,
\[
v_p(n) = k \;\Longleftrightarrow\; p^k \mid n \;\land\; p^{k+1} \nmid n,
\]
together with exact additivity $v_p(ab) = v_p(a) + v_p(b)$ for prime $p$ and $a, b > 0$ (\texttt{vp\_mul}). Strong induction on $n$ then yields the fundamental prime-power factorization:

\begin{theorem}[Prime-Power Factorization, \texttt{eq\_prod\_prime\_powers}]
For all $n, m \in \mathbb{N}$ with $1 \le n \le m$,
\[
n = \prod_{p \in \mathrm{primesUpTo}(m)} p^{v_p(n)}.
\]
\end{theorem}

\section{Binomial Coefficients and Central Binomial Bounds}
\label{sec:binom}

Sections~3 and~4 define the factorial \texttt{fact} and binomial coefficient \texttt{binom} by Pascal's recurrence: $\binom{n}{0} = 1$, $\binom{0}{k+1} = 0$, and $\binom{n+1}{k+1} = \binom{n}{k} + \binom{n}{k+1}$. We establish $\binom{n}{k} = 0$ for $n < k$, $\binom{n}{n} = 1$, symmetry $\binom{n}{n-k} = \binom{n}{k}$ (\texttt{binom\_symm}), the factorial identity $\binom{n}{k} k! (n-k)! = n!$ (\texttt{binom\_mul\_fact}), positivity $\binom{n}{k} > 0$ for $k \le n$ (\texttt{binom\_pos}), and the row-sum identity $\sum_{k=0}^{n} \binom{n}{k} = 2^n$ (\texttt{sum\_binom}).

Using the ratio identity $\binom{n}{k}(n-k) = \binom{n}{k+1}(k+1)$, we prove monotonicity $\binom{n}{k} \le \binom{n}{k+1}$ for $2k+1 \le n$ (\texttt{binom\_le\_binom\_succ\_of\_le\_half}) and hence maximality of the central binomial coefficient $\binom{2n}{k} \le \binom{2n}{n}$ for all $k$ (\texttt{binom\_le\_central}).

\begin{lemma}[Central Binomial Bounds]
\leavevmode
\begin{enumerate}
\item (\texttt{central\_binom\_lower}) For every $n \ge 1$, $4^n \le 2n \binom{2n}{n}$.
\item (\texttt{odd\_central\_binom\_le}) For every $k \in \mathbb{N}$, $\binom{2k+1}{k} \le 4^k$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), $\binom{2n}{n} \ge \binom{2n}{1} = 2n \ge 2$ for $n \ge 1$, so the two boundary terms $\binom{2n}{0} + \binom{2n}{2n} = 2$ are bounded by $\binom{2n}{n}$ and each of the $2n - 1$ interior terms is bounded by $\binom{2n}{n}$:
\[
4^n = \sum_{k=0}^{2n} \binom{2n}{k} \le 2 + (2n-1)\binom{2n}{n} \le 2n\binom{2n}{n}.
\]
For~(2), both $j = k$ and $j = k + 1$ appear in $\sum_{j=0}^{2k+1} \binom{2k+1}{j} = 2^{2k+1} = 2 \cdot 4^k$ and are equal by symmetry, giving $2\binom{2k+1}{k} \le 2 \cdot 4^k$.
\end{proof}

\section{Legendre's Formula and Exponent Bounds on \texorpdfstring{$\binom{2n}{n}$}{C(2n, n)}}
\label{sec:legendre}

In Section~5, we define \texttt{legendre p n} recursively via fuel-stabilized \texttt{legendreAux p n fuel} satisfying
\[
L_p(n) = \begin{cases} \lfloor n/p \rfloor + L_p(\lfloor n/p \rfloor) & \text{if } 2 \le p \text{ and } n > 0, \\ 0 & \text{otherwise.} \end{cases}
\]
We prove Legendre's formula in both recursive and finite-sum forms:
\begin{theorem}[Legendre's Formula]
Let $p$ be prime and $n \in \mathbb{N}$.
\begin{enumerate}
\item (\texttt{vp\_fact\_eq\_legendre}) $v_p(n!) = L_p(n)$.
\item (\texttt{legendre\_eq\_sum}) Whenever $n < p^{r+1}$, $L_p(n) = \sum_{i=1}^{r} \lfloor n/p^i \rfloor$.
\end{enumerate}
\end{theorem}
Applying $v_p$ to $\binom{2n}{n}(n!)^2 = (2n)!$ gives \texttt{vp\_central\_binom\_add\_legendre}:
\[
v_p\!\left(\binom{2n}{n}\right) + 2 L_p(n) = L_p(2n).
\]
Using the elementary quotient bound $\lfloor 2a/b \rfloor \le 2\lfloor a/b \rfloor + 1$ (\texttt{div\_two\_mul\_le}) and the existence of $r$ with $p^r \le 2n < p^{r+1}$ (\texttt{exists\_floor\_log}), we derive the three classic Erd\H{o}s exponent bounds:

\begin{proposition}[Prime Exponents in $\binom{2n}{n}$]
Let $p$ be prime.
\begin{enumerate}
\item (\texttt{pow\_vp\_central\_binom\_le}) For every $n \ge 1$, $p^{v_p(\binom{2n}{n})} \le 2n$.
\item (\texttt{vp\_central\_binom\_le\_one\_of\_sq\_gt}) For every $n \ge 1$, if $2n < p^2$, then $v_p(\binom{2n}{n}) \le 1$.
\item (\texttt{vp\_central\_binom\_eq\_zero\_of\_two\_thirds\_lt}) For every $n \ge 3$, if $2n < 3p$ and $p \le n$, then $v_p(\binom{2n}{n}) = 0$.
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), since $n < 2n < p^{r+1}$, comparing the length-$r$ finite sums yields $L_p(2n) \le 2 L_p(n) + r$, so $v_p(\binom{2n}{n}) \le r$ and hence $p^{v_p(\binom{2n}{n})} \le p^r \le 2n$. Part~(2) is immediate: if $v_p(\binom{2n}{n}) \ge 2$, then $p^2 \le 2n$, a contradiction. For~(3), $n \ge 3$ and $2n < 3p$ force $p \ge 3$, so $2n < 3p \le p^2$. Thus only the $i = 1$ term appears in both Legendre sums, with $\lfloor n/p \rfloor = 1$ and $\lfloor 2n/p \rfloor = 2$, giving $v_p(\binom{2n}{n}) = 2 - 2\cdot 1 = 0$.
\end{proof}
(Note that the hypothesis $n \ge 3$ in~(3) is sharp: for $n = 2$ and $p = 2$, we have $4/3 < 2 \le 2$ while $\binom{4}{2} = 6$ is divisible by~$2$.)

\section{Erd\H{o}s's Primorial Bound}
\label{sec:primorial}

Section~6 defines the primorial $\mathrm{primorial}(m) = \prod_{p \in \mathrm{primesUpTo}(m)} p$ and the interval product $\mathrm{primesIn}(lo, hi) = \{p \in \mathrm{primesUpTo}(hi) : lo \le p\}$. From prefix stability (\texttt{primesUpTo\_filter\_le}) we obtain the split identity $\mathrm{primorial}(b) = \mathrm{primorial}(a) \cdot \prod_{a+1 \le p \le b} p$ for $a \le b$ (\texttt{primorial\_split}).

\begin{lemma}[Upper-Half Primes Divide Odd Central Binomials, \texttt{prodList\_primesIn\_dvd\_odd\_central}]
For every $k \in \mathbb{N}$,
\[
\prod_{\substack{p \text{ prime} \\ k+2 \le p \le 2k+1}} p \;\Big|\; \binom{2k+1}{k}.
\]
\end{lemma}
\begin{proof}
Every prime $p$ with $k+2 \le p \le 2k+1$ divides $(2k+1)! = \binom{2k+1}{k}\, k!\,(k+1)!$ but divides neither $k!$ nor $(k+1)!$, so $p \mid \binom{2k+1}{k}$ by Euclid's lemma. Distinct primes are pairwise coprime, so \texttt{dvd\_of\_distinct\_primes\_dvd} yields the divisibility of the product.
\end{proof}

\begin{theorem}[Erd\H{o}s's Primorial Bound, \texttt{primorial\_le\_four\_pow}]
For every $m \in \mathbb{N}$, $\mathrm{primorial}(m) \le 4^m$.
\end{theorem}
\begin{proof}
By strong induction on $m$. For $m \in \{0, 1, 2\}$, we check $1 \le 1$, $1 \le 4$, and $2 \le 16$ directly. For even $m \ge 4$, $m$ is composite, so $\mathrm{primorial}(m) = \mathrm{primorial}(m-1) \le 4^{m-1} \le 4^m$. For odd $m = 2k+1$ with $k \ge 1$, combining the split identity, the inductive hypothesis on $k+1 < m$, the divisibility lemma above, and $\binom{2k+1}{k} \le 4^k$ gives
\[
\mathrm{primorial}(2k+1) = \mathrm{primorial}(k+1) \cdot \prod_{k+2 \le p \le 2k+1} p \le 4^{k+1} \cdot 4^k = 4^{2k+1}. \qedhere
\]
\end{proof}

\section{Large-\texorpdfstring{$n$}{n} Proof, Explicit Prime Chain, and Main Theorem}
\label{sec:large}

Section~7 establishes the elementary inequality closing Erd\H{o}s's proof for all $n \ge 481$:

\begin{lemma}[Exponential Growth Bound, \texttt{pow\_six\_le\_two\_pow}]
For every $m \ge 32$, $m^6 \le 2^{m-2}$.
\end{lemma}
\begin{proof}
For every $m \ge 9$, $9(m+1) \le 10m$, so $9^6 (m+1)^6 \le 10^6 m^6 \le 2 \cdot 9^6 m^6$ (since $10^6 = 1{,}000{,}000 \le 1{,}062{,}882 = 2 \cdot 9^6$), yielding $(m+1)^6 \le 2m^6$ (\texttt{pow\_six\_step}). At the base case $m = 32$, $32^6 = (2^5)^6 = 2^{30} = 2^{32-2}$ holds identically. Induction on $m - 32$ completes the proof.
\end{proof}

\begin{lemma}[Erd\H{o}s's Inequality, \texttt{erdos\_inequality}]
For every $n \ge 481$ and $s \in \mathbb{N}$ satisfying $s^2 \le 2n < (s+1)^2$,
\[
(2n)^{s+1} \cdot 4^{\lfloor 2n/3 \rfloor} < 4^n.
\]
\end{lemma}
\begin{proof}
Since $2n \ge 962 > 31^2$, we have $s \ge 31$ and $m := s + 1 \ge 32$. Applying \texttt{pow\_six\_le\_two\_pow} gives
\[
(2n)^{3m} < (m^2)^{3m} = (m^6)^m \le (2^{m-2})^m = 2^{(s-1)(s+1)} \le 2^{s^2} \le 2^{2n} = 4^n.
\]
Since $3 \lfloor 2n/3 \rfloor \le 2n$, multiplying by $4^{3\lfloor 2n/3 \rfloor} \le 4^{2n}$ yields
\[
\bigl((2n)^m \cdot 4^{\lfloor 2n/3 \rfloor}\bigr)^3 = (2n)^{3m} \cdot 4^{3\lfloor 2n/3 \rfloor} < 4^n \cdot 4^{2n} = (4^n)^3,
\]
and the claim follows from monotonicity of cubing on $\mathbb{N}$.
\end{proof}

\begin{theorem}[Bertrand's Postulate for $n \ge 481$, \texttt{bertrand\_large}]
For every $n \ge 481$, there exists a prime $p$ with $n < p \le 2n$.
\end{theorem}
\begin{proof}
Suppose for contradiction that no prime lies in $(n, 2n]$. Every prime dividing $\binom{2n}{n}$ divides $(2n)!$, hence satisfies $p \le 2n$, and by assumption $p \le n$. By \texttt{vp\_central\_binom\_eq\_zero\_of\_two\_thirds\_lt}, every prime with $t := \lfloor 2n/3 \rfloor < p \le n$ has exponent $0$ in $\binom{2n}{n}$. Let $s = \lfloor \sqrt{2n} \rfloor$ (via \texttt{exists\_isqrt}); then $s \le t$ and prime-power factorization over $\mathrm{primesUpTo}(t)$ splits into $p \le s$ and $s < p \le t$:
\begin{itemize}
\item For each $p \le s$, $p^{v_p(\binom{2n}{n})} \le 2n$ (\texttt{pow\_vp\_central\_binom\_le}), and there are at most $s$ such primes (\texttt{primesUpTo\_length\_le}), contributing at most $(2n)^s$.
\item For each $s < p \le t$, we have $2n < (s+1)^2 \le p^2$, so $v_p(\binom{2n}{n}) \le 1$ (\texttt{vp\_central\_binom\_le\_one\_of\_sq\_gt}), contributing at most $\mathrm{primorial}(t) \le 4^t$ (\texttt{primorial\_le\_four\_pow}).
\end{itemize}
Thus $\binom{2n}{n} \le (2n)^s \cdot 4^t$. Combining with \texttt{central\_binom\_lower} yields $4^n \le 2n\binom{2n}{n} \le (2n)^{s+1} \cdot 4^t$, contradicting \texttt{erdos\_inequality}.
\end{proof}

In Section~8, we verify the 11-prime Landau--Chebyshev chain
\[
2,\; 3,\; 5,\; 7,\; 13,\; 23,\; 43,\; 83,\; 163,\; 317,\; 631
\]
purely via kernel reduction of \texttt{isPrimeBool} (using \texttt{by decide}, no \texttt{native\_decide}). Each consecutive pair satisfies $p_{i+1} < 2p_i$, so a direct case split (\texttt{bertrand\_small}) covers every $1 \le n \le 630$. Combining \texttt{bertrand\_small} and \texttt{bertrand\_large} yields the main theorem and its immediate corollaries:

\begin{theorem}[Main Results, Section~9]
\leavevmode
\begin{enumerate}
\item (\texttt{bertrand\_postulate}) For every $n \ge 1$, there exists a prime $p$ with $n < p \le 2n$.
\item (\texttt{bertrand\_strict}) For every $n \ge 2$, there exists a prime $p$ with $n < p < 2n$ (since $2n$ is composite for $n \ge 2$).
\item (\texttt{exists\_prime\_gt}, \texttt{infinitely\_many\_primes}) For every $n \in \mathbb{N}$, there exists a prime $p > n$, and hence infinitely many primes.
\end{enumerate}
\end{theorem}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{BertrandPostulate.lean} (1{,}845 lines, 76{,}716 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 29 depend on \texttt{[propext, Classical.choice, Quot.sound]} and 1 (\texttt{prodList\_filter\_split}) depends only on \texttt{[propext]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Filter product split & \texttt{prodList\_filter\_split} & \texttt{propext} \\
Euclid's lemma & \texttt{IsPrime.dvd\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Distinct prime product dvd. & \texttt{dvd\_of\_distinct\_primes\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime divisor existence & \texttt{exists\_prime\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Trial-division soundness & \texttt{isPrimeBool\_eq\_true\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Valuation divisibility & \texttt{pow\_vp\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Valuation maximality & \texttt{not\_pow\_succ\_vp\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Valuation characterization & \texttt{vp\_eq\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Valuation additivity & \texttt{vp\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime-power factorization & \texttt{eq\_prod\_prime\_powers} & \texttt{propext, Classical.choice, Quot.sound} \\
Binomial factorial identity & \texttt{binom\_mul\_fact} & \texttt{propext, Classical.choice, Quot.sound} \\
Binomial row sum & \texttt{sum\_binom} & \texttt{propext, Classical.choice, Quot.sound} \\
Central binomial maximum & \texttt{binom\_le\_central} & \texttt{propext, Classical.choice, Quot.sound} \\
Central binomial lower bound & \texttt{central\_binom\_lower} & \texttt{propext, Classical.choice, Quot.sound} \\
Odd central binomial bound & \texttt{odd\_central\_binom\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Legendre's formula & \texttt{vp\_fact\_eq\_legendre} & \texttt{propext, Classical.choice, Quot.sound} \\
Legendre finite-sum form & \texttt{legendre\_eq\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
Central binomial valuation & \texttt{vp\_central\_binom\_add\_legendre} & \texttt{propext, Classical.choice, Quot.sound} \\
Exponent bound $\le 2n$ & \texttt{pow\_vp\_central\_binom\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Exponent $\le 1$ ($p^2 > 2n$) & \texttt{vp\_central\_binom\_le\_one\_of\_sq\_gt} & \texttt{propext, Classical.choice, Quot.sound} \\
Middle-prime exclusion & \texttt{vp\_central\_binom\_eq\_zero\_of\_two\_thirds\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
Upper primes dvd. odd central & \texttt{prodList\_primesIn\_dvd\_odd\_central} & \texttt{propext, Classical.choice, Quot.sound} \\
Erd\H{o}s's primorial bound & \texttt{primorial\_le\_four\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Growth bound $m^6 \le 2^{m-2}$ & \texttt{pow\_six\_le\_two\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Erd\H{o}s's key inequality & \texttt{erdos\_inequality} & \texttt{propext, Classical.choice, Quot.sound} \\
Bertrand for $n \ge 481$ & \texttt{bertrand\_large} & \texttt{propext, Classical.choice, Quot.sound} \\
Primality of $631$ & \texttt{prime\_631} & \texttt{propext, Classical.choice, Quot.sound} \\
Bertrand for $1 \le n \le 630$ & \texttt{bertrand\_small} & \texttt{propext, Classical.choice, Quot.sound} \\
Bertrand's postulate & \texttt{bertrand\_postulate} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict upper-bound variant & \texttt{bertrand\_strict} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{BertrandPostulate.lean} (namespace \texttt{BertrandPostulate}; verbatim transcript in \texttt{anc/verification.log}). Totals: 29 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 1 using \texttt{[propext]}, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}